\documentclass[
  aps,
  pra,
  reprint,
  superscriptaddress,
  amsfonts,amssymb,amsmath
]{revtex4-2}

\usepackage{newtxtext}
\usepackage{amsthm}
\usepackage[colorlinks=true,allcolors=blue,setpagesize=false]{hyperref}

\makeatletter
\let\auto@bib@innerbib\@empty
\let\@bibdataout@init\relax
\let\write@bibliographystyle\relax
\makeatother

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{conjecture}{Conjecture}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\corank}{\operatorname{corank}}
\newcommand{\topc}[1]{[#1]_{\mathrm{top}}}
\newcommand{\tr}{\operatorname{tr}}

\begin{document}

\title{Counting BPS states in the SUSY SYK model with a cubic supercharge}
\author{Masahiro Hoshino}
\email{hoshino-masahiro921@g.ecc.u-tokyo.ac.jp}
\affiliation{Department of Physics, The University of Tokyo, 7-3-1 Hongo, Bunkyo-ku, Tokyo 113-0033, Japan}
\begin{abstract}
  We study the number of Bogomol'nyi-Prasad-Sommerfield (BPS) states in the $\mathcal N=2$ supersymmetric Sachdev-Ye-Kitaev model of $n$ complex fermions with a cubic supercharge.
  Since the fermion number is conserved modulo three, a Witten index can be defined for each residue class of the fermion number, and these indices give a lower bound on the number of BPS states.
  We prove that this bound is attained for generic coefficients of the supercharge unless $n\equiv1\pmod4$.
  For $n\equiv1\pmod4$ with $n>1$, we show that there are always additional BPS states, whose contributions to the indices cancel, and that their fraction among all BPS states tends to zero as $n\to\infty$.
  In the proofs we use the fact that the BPS states correspond to the cohomology of multiplication by an element of degree three on the exterior algebra.
  For $n\not\equiv1\pmod4$ we thereby prove a conjecture of Moreno-Soc\'ias and Snellman on the Hilbert series of the quotient of the exterior algebra by the ideal generated by a generic form, in the case of degree three.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In the $\mathcal N=2$ supersymmetric version of the Sachdev-Ye-Kitaev (SYK) model~\cite{SachdevYe,Kitaev,Fu}, the number of supersymmetric ground states grows exponentially with the number $n$ of complex fermions~\cite{Fu}.
The Witten index~\cite{Witten}, which counts these states with a sign given by the parity of the fermion number, vanishes in this model, so their number cannot be inferred from it.
For a supercharge that is cubic in the fermion creation operators, however, the fermion number is conserved modulo three, and one can define an index for each of its residue classes~\cite{Fu}.
The sum of the absolute values of these three indices is a lower bound on the number of ground states.

We prove that this bound is attained for generic cubic supercharges if $n\not\equiv1\pmod4$.
For $n\equiv1\pmod4$ with $n>1$, there are always additional ground states, whose contributions to the indices cancel.
We determine their number for small $n$ and show that their fraction among all ground states tends to zero as $n\to\infty$.
To prove these results, we reformulate the counting problem in terms of the exterior algebra.
In this section we define the model, explain this reformulation, and relate our results to the indices and to known conjectures on the exterior algebra.

\subsection{SYK model and exterior algebra}

We now define the $\mathcal N=2$ supersymmetric SYK model, which describes $n$ complex fermions with a random cubic supercharge~\cite{Fu}.
Let $\psi_i,\psi_i^\dagger$ be fermion annihilation and creation operators with $\{\psi_i,\psi_j^\dagger\}=\delta_{ij}$ and $\{\psi_i,\psi_j\}=0$.
The supercharge is \begin{equation} \mathcal Q=i\sum_{1\leq i<j<k\leq n} C_{ijk}\psi_i^\dagger\psi_j^\dagger\psi_k^\dagger. \label{eq:syk} \end{equation}
It raises the fermion number by three and satisfies $\mathcal Q^2=0$.
The coefficients $C_{ijk}$ are independent complex Gaussian random variables with mean zero, $\mathbb E[C_{ijk}^2]=0$, and $\mathbb E[|C_{ijk}|^2]=2J/n^2$, where $J>0$ sets the energy scale.
The Hamiltonian of the model is $\mathcal H=\{\mathcal Q,\mathcal Q^\dagger\}$.
It preserves the fermion number $p$.
Following Ref.~\cite{Vegh}, we write $\ell=2p-n$, which vanishes at half filling, i.e., when $p=n/2$.
Since $\mathcal Q$ raises $p$ by three, it raises $\ell$ by six.
The $U(1)_R$ charge, or $R$-charge, is normalized so that it vanishes at half filling and $\mathcal Q$ raises it by one.
It is therefore equal to $\ell/6$.

To count the ground states, we relate them to the cohomology of $\mathcal Q$.
A state of zero energy is called a Bogomol'nyi-Prasad-Sommerfield (BPS) state.
Since $\langle\Psi|\mathcal H|\Psi\rangle=\|\mathcal Q|\Psi\rangle\|^2+\|\mathcal Q^\dagger|\Psi\rangle\|^2$, a state $|\Psi\rangle$ is a BPS state if and only if both $\mathcal Q$ and $\mathcal Q^\dagger$ annihilate it.
Each class in $\ker\mathcal Q/\operatorname{im}\mathcal Q$ has a unique representative orthogonal to $\operatorname{im}\mathcal Q$, and a state is orthogonal to $\operatorname{im}\mathcal Q$ if and only if $\mathcal Q^\dagger$ annihilates it.
The number of BPS states is therefore the dimension of this cohomology.

We now translate this problem into the language of the exterior algebra.
The Fock space is the exterior algebra $E=\Lambda\mathbb C^n$, and the states of fermion number $p$ form $E_p=\Lambda^p\mathbb C^n$.
Let $(e_i)$ be the standard basis of $\mathbb C^n$.
Each $\psi_i^\dagger$ acts by exterior multiplication by $e_i$.
Replacing $\psi_i^\dagger$ by $e_i$ in Eq.~\eqref{eq:syk} thus gives an element $f\in E_3=\Lambda^3\mathbb C^n$ with $\mathcal Q u=fu$ for every $u\in E$.
We call an element of $\Lambda^3\mathbb C^n$ a \emph{cubic}, since it has degree three in the basis vectors $e_i$; it is also known as a trivector or a three-form.
The resulting correspondence is listed in Table~\ref{tab:dictionary}, and from Sec.~\ref{sec:ordinary} on we use only the notation in its right column.

The dimensions of the cohomology are determined by the ranks of multiplication by $f$.
Set $E_p=0$ outside $0\leq p\leq n$.
The cohomology of multiplication by $f$ is \begin{equation} H^\ell(f)=\frac{\ker(f:E_p\to E_{p+3})}{\operatorname{im}(f:E_{p-3}\to E_p)}, \label{eq:cohomology} \end{equation} where $\ell=2p-n$.
The elements of this kernel are called cocycles, and those of this image are called coboundaries.
We set $H^\ell(f)=0$ if $\ell\not\equiv n\pmod2$, since no degree $p$ corresponds to such $\ell$.
Let $r_p$ be the rank of multiplication by $f$ on $E_p$.
The kernel in Eq.~\eqref{eq:cohomology} has dimension $\binom np-r_p$ and the image has dimension $r_{p-3}$, so \begin{equation} \dim H^\ell(f)=\binom np-r_p-r_{p-3}. \label{eq:rank} \end{equation}

\begin{table}[t]
  \caption{\label{tab:dictionary}Correspondence between the SYK model and the exterior algebra.
    Here $f^*$ is the adjoint of multiplication by $f$.}
  \begin{ruledtabular}
    \begin{tabular}{ll}
      SYK model                     & Exterior algebra                             \\ \hline
      $n$ complex fermions          & $\mathbb C^n$ with basis $(e_i)$             \\
      Fermion number $p$            & Degree $p$ in $E=\Lambda\mathbb C^n$         \\
      Supercharge $\mathcal Q$      & Multiplication by $f\in\Lambda^3\mathbb C^n$ \\
      Hamiltonian $\mathcal H$      & Laplacian $ff^*+f^*f$                        \\
      $U(1)_R$ charge               & $\ell/6$ with $\ell=2p-n$                    \\
      BPS states at charge $\ell/6$ & Cohomology $H^\ell(f)$                       \\
      Ground state degeneracy       & $\sum_\ell\dim H^\ell(f)$
    \end{tabular}
  \end{ruledtabular}
\end{table}

The ranks $r_p$ depend on $f$, and our results hold for all cubics whose ranks are as large as possible.
We call a cubic \emph{generic} if every $r_p$ takes the maximal value attained by cubics in $\Lambda^3\mathbb C^n$.
By Eq.~\eqref{eq:rank}, the dimensions of $H^\ell(f)$ for generic $f$ are the smallest possible at every $\ell$.
The dimension of $H^\ell$ for any particular cubic is thus an upper bound on its dimension for generic cubics.
There is a nonzero polynomial in the coefficients $C_{ijk}$ such that every cubic at which it does not vanish is generic~\cite{Chang}.
To construct it, regard the $C_{ijk}$ as variables, so that the minors of the matrix of $f:E_p\to E_{p+3}$ are polynomials in the $C_{ijk}$.
For each $p$ consider the minors that are not identically zero, and choose one of the largest order.
If the matrix itself is identically zero, take the constant polynomial $1$ instead.
The product of these minors is a nonzero polynomial, and every $r_p$ is maximal wherever it does not vanish.
Since the zero set of a nonzero polynomial has Lebesgue measure zero, the cubic of the SYK model, whose coefficients are Gaussian random variables, is generic with probability one.
When several cubics or other forms are chosen together, \emph{generic} means that their coefficients lie in a suitable nonempty Zariski open set, that is, outside the set of common zeros of finitely many polynomials, at least one of which is not identically zero.

\subsection{Number of BPS states}

Although the dimensions of $H^\ell(f)$ depend on $f$, some of their alternating sums do not.
For $s=0,1,2$, let $I_s$ be the sum of $(-1)^p\dim H^{2p-n}(f)$ over all $p\equiv s\pmod3$.
We call $I_0,I_1,I_2$ the indices.
To compute them, we insert Eq.~\eqref{eq:rank} into this sum.
Each rank $r_p$ then appears twice, in the terms of degrees $p$ and $p+3$.
These degrees are congruent modulo three but differ in parity, so all ranks cancel and we obtain \begin{align} I_s&=\sum_{p\equiv s\pmod3}(-1)^p\dim H^{2p-n}(f)\notag\\ &=\sum_{p\equiv s\pmod3}(-1)^p\binom np. \label{eq:witten} \end{align}
Up to sign, $I_s$ is the Euler characteristic of the complex formed by the spaces $E_p$ with $p\equiv s\pmod3$.
In the SYK model, $I_s$ is the number of BPS states with $p\equiv s\pmod3$, counted with the sign $(-1)^p$~\cite{Fu}.
The Witten index is the sum $I_0+I_1+I_2=\sum_p(-1)^p\binom np$, which vanishes.
From the first line of Eq.~\eqref{eq:witten}, we see that $\sum_s|I_s|$ is a lower bound on the total dimension $\sum_\ell\dim H^\ell(f)$, which is the number of BPS states.

The three indices can be read off from the polynomial $h_f(t)=\sum_p\dim H^{2p-n}(f)t^p$.
Since $t^3\equiv-1$ modulo $1+t^3$, the coefficient of $t^s$ in the remainder of $h_f(t)$ on division by $1+t^3$ is $(-1)^sI_s$.
To compute this remainder, we multiply Eq.~\eqref{eq:rank} by $t^p$ and sum over $p$.
The terms containing the ranks sum to $-(1+t^3)\sum_p r_pt^p$, which vanishes modulo $1+t^3$.
Since $(1+t)^3\equiv3t(1+t)$ modulo $1+t^3$, we obtain \begin{align} h_f(t)&\equiv(1+t)^n\notag\\ &\equiv\begin{cases}3^{m-1}t^{m-1}(1+t)^2 & n=2m,\\ 3^m t^m(1+t) & n=2m+1, \end{cases} \label{eq:index} \end{align} where the congruences are modulo $1+t^3$.

The cohomology is also constrained by duality.
For $u\in E$ let $\topc{u}$ be the coefficient of $e_1e_2\cdots e_n$ in $u$.
The map $(u,v)\mapsto\topc{uv}$ is a perfect pairing between $E_p$ and $E_{n-p}$, under which multiplication by $f$ is its own transpose up to sign.
Hence $r_p=r_{n-3-p}$ and $H^{-\ell}(f)\simeq H^\ell(f)^*$.

We now turn to the values of $\ell$ for which BPS states exist.
The number of BPS states has been computed numerically for small $n$~\cite{Fu,Sannomiya,Kanazawa}.
Such states were found only at $|\ell|\leq3$, and at $\ell=\pm3$ only for $n\equiv1\pmod4$~\cite{Fu,Kanazawa}.
Berkooz et al.~\cite[Sec.~5.3]{Berkooz} gave a heuristic count of the BPS states at $|\ell|<3$, and Chang et al.~\cite{Chang} related the concentration of BPS states at small $R$-charge to chaotic properties of the supercharge.
We prove in Sec.~\ref{sec:ordinary} that all BPS states satisfy $|\ell|\leq3$ for generic coefficients and every $n$.
In particular, there are no BPS states at fermion number $p$ if $n>2p+3$.

Since all BPS states satisfy $|\ell|\leq3$, their number at every $\ell$ except $\pm3$ is determined by the three indices.
The values $\ell=3$ and $\ell=-3$ correspond to degrees $p$ that differ by three, so they contribute to a single index with opposite signs, and by duality these contributions cancel.
The values with $|\ell|<3$ correspond to degrees that are distinct modulo three, so each $\dim H^\ell(f)$ with $|\ell|<3$ is equal to one of the indices up to sign.
From Eq.~\eqref{eq:index} we obtain \begin{equation} \dim H^\ell(f)=\frac23\,3^{n/2}\cos\!\left(\frac{\pi\ell}{6}\right),\qquad |\ell|<3, \label{eq:cosine} \end{equation} where $\ell\equiv n\pmod2$.
These values were first found numerically by Fu et al.~\cite{Fu}.
It remains to count the BPS states at $\ell=\pm3$.
For generic coefficients they exist only if $n=4k+1$ for an integer $k$, and by duality their numbers at $\ell=3$ and $\ell=-3$ are equal.
We write $b_n=\dim H^3(f)=\dim H^{-3}(f)$ for this number.
We show in Sec.~\ref{sec:exceptional} that $b_n$ is odd for $k\geq1$, and we determine it through $n=29$.
For large $k$ we prove $b_{4k+1}/9^k=O(1/\log k)$ in Sec.~\ref{sec:bounds}, while the exact value for $k\geq8$ remains open (Sec.~\ref{sec:outlook}).
It follows that the logarithm of the number of BPS states is $(n/2)\log3+O(1)$, in agreement with the ground state entropy found at large $n$ in Ref.~\cite{Fu}.

\subsection{Ideals of the exterior algebra}

From our results we can also answer questions about ideals of the exterior algebra $E$ generated by one element.
Let $(f)$ be the ideal generated by $f$, and let $\operatorname{Ann}(f)=\{u\in E:fu=0\}$ be the annihilator of $f$, which is also an ideal.
Then $H^{2p-n}(f)=\operatorname{Ann}(f)_p/(f)_p$, which vanishes if and only if the two ideals agree in degree $p$.
Fr\"oberg et al.~\cite[Problem~Q]{Froberg} asked whether they agree below degree $(n-d)/2$ for a generic form of odd degree $d$.
Since $H^\ell(f)=0$ for $|\ell|>3$, the answer is affirmative for cubics.
We also obtain the cubic case of the formula for the ranks $r_p$ conjectured by Chryssanthacopoulos and Vegh~\cite[Conjecture~A.1]{Vegh}.

A closely related problem is to determine the Hilbert series $\operatorname{Hilb}_{E/(f)}(t)=\sum_p\dim(E/(f))_p\,t^p$ for generic $f$.
Moreno-Soc\'ias and Snellman conjectured a formula for this series~\cite[Conjecture~6.2]{Moreno}.
Lundqvist and Nicklasson obtained a lower bound on this series, with respect to the lexicographic order of the coefficients, and verified the conjecture for cubics through $n=17$~\cite{Lundqvist}.
We prove the conjectured formula for cubics with $n\not\equiv1\pmod4$.
For $n=4k+1$ we show that only the coefficient of $t^{2k+2}$ depends on $b_n$, and we determine all other coefficients.

\section{Cohomology of generic cubics}\label{sec:ordinary}

In this section we compute the cohomology of generic cubics for $n\not\equiv1\pmod4$ and show that its total dimension is equal to the lower bound $\sum_s|I_s|$ obtained from Eq.~\eqref{eq:witten}.
Let $E=\Lambda\mathbb C^n$ be the exterior algebra and $E_p=\Lambda^p\mathbb C^n$ its part of degree $p$.
A cubic $f\in\Lambda^3\mathbb C^n$ satisfies $f^2=0$, so multiplication by $f$ makes $E$ a complex.
We index its cohomology by $\ell=2p-n$ as in Eq.~\eqref{eq:cohomology}, so $H^\ell(f)$ is the kernel of $f:E_p\to E_{p+3}$ modulo the image of $f:E_{p-3}\to E_p$.
A cubic $f$ is generic if, for every $p$, the rank of multiplication by $f$ on $E_p$ is the largest attained by any cubic in $\Lambda^3\mathbb C^n$.
We first state the dimensions of $H^\ell(f)$ for generic $f$ and reduce the proof to $n\equiv3\pmod4$.
We then join two cubics through a new variable, prove the theorem by induction, and derive the Hilbert series of $E/(f)$.

\begin{theorem}\label{thm:main}
  Let $n\geq2$ with $n\not\equiv1\pmod4$, and let $f\in\Lambda^3\mathbb C^n$ be generic.
  The dimensions of $H^\ell(f)$ are \begin{equation} \begin{array}{c|ccc} &\ell=0&\ell=\pm1&\ell=\pm2\\ \hline n=2m &2\cdot3^{m-1}&0&3^{m-1}\\ n=2m+1 &0&3^m&0 \end{array} \label{eq:counts} \end{equation} where, for example, the column $\ell=\pm1$ gives $\dim H^1(f)=\dim H^{-1}(f)$.
  For every other $\ell$ we have $H^\ell(f)=0$.
  In terms of the exterior degree $p=(n+\ell)/2$, the values $\ell=0,\pm2$ correspond to $p=m,m\pm1$ for $n=2m$, and $\ell=-1,1$ correspond to $p=m,m+1$ for $n=2m+1$.
  In particular, $\sum_\ell\dim H^\ell(f)=\sum_{s=0}^2|I_s|$ with $I_s=\sum_{p\equiv s\pmod3}(-1)^p\binom np$.
\end{theorem}

In the proof we combine cubics in different numbers of variables, for which we use the following terminology.
A \emph{system} is a pair $(V,f)$ of a finite-dimensional complex vector space $V$ and an element $f\in\Lambda^3V$, and the elements of a basis of $V$ are called its variables.
A choice of basis identifies $V$ with $\mathbb C^n$ for $n=\dim V$, so the definitions of $H^\ell(f)$ and of generic cubics apply to every system.
A \emph{free variable} is the system $(\mathbb C,0)$, and a \emph{triple} is the system $(\mathbb C^3,e_1e_2e_3)$.
We say that a system or its cubic is \emph{concentrated} at certain values of $\ell$ if its cohomology vanishes at all other values.
A free variable and a triple are both concentrated at $\ell=\pm1$.

To prove the theorem, it suffices to find a cubic concentrated at $\ell=\pm1$ for each $n\equiv3\pmod4$.
The \emph{direct sum} of two systems $(V,f)$ and $(W,g)$ is the system $(V\oplus W,f+g)$.
Its cohomology is given by the K\"unneth formula \begin{equation} H^\ell(f+g)=\bigoplus_{i+j=\ell}H^i(f)\otimes H^j(g). \label{eq:product} \end{equation}
Suppose that for each $a\geq1$ there is a cubic in $4a-1$ variables concentrated at $\ell=\pm1$.
Taking its direct sum with a free variable or a triple, we obtain a cubic in $4a$ or $4a+2$ variables, respectively, that is concentrated at $\ell=0,\pm2$ by Eq.~\eqref{eq:product}.
For $n=2$ we take two free variables.
Since the dimension of $H^\ell(f)$ is the smallest possible for generic $f$ at every $\ell$, a generic cubic is also concentrated at $\ell=0,\pm2$ for even $n$ and at $\ell=\pm1$ for $n\equiv3\pmod4$.
In both cases the corresponding degrees $p$ are distinct modulo three, and hence all the dimensions in Eq.~\eqref{eq:counts} follow from Eq.~\eqref{eq:index}.
It therefore remains to construct a cubic concentrated at $\ell=\pm1$ in $4a-1$ variables for each $a\geq1$.

\subsection{Joining two systems}

We construct cubics concentrated at $\ell=\pm1$ inductively from two smaller systems $A$ and $B$ with cubics $f_A$ and $f_B$.
We say that the cubic $f_A+f_B+w\omega$, where $w$ is a new variable and $\omega$ is a two-form in the variables of $A$ and $B$, is obtained by \emph{joining} $A$ and $B$ through $w$.
The effect of $w$ on the cohomology is described by the following exact sequence~\cite{Chang,Vegh}.

\begin{lemma}\label{lem:cone}
  Let $f\in\Lambda^3V$ and $\omega\in\Lambda^2V$, and let $w$ be a new variable, so that $f+w\omega\in\Lambda^3(V\oplus\mathbb Cw)$.
  The cohomology of $f+w\omega$ fits into the exact sequence \begin{align} 0\longrightarrow&\operatorname{coker}\bigl(\omega:H^{\ell-5}(f)\to H^{\ell-1}(f)\bigr)\notag\\ \longrightarrow&\ H^\ell(f+w\omega)\notag\\ \longrightarrow&\ker\bigl(\omega:H^{\ell+1}(f)\to H^{\ell+5}(f)\bigr)\longrightarrow0, \label{eq:exact} \end{align} where $\omega$ denotes the map induced by multiplication by $\omega$.
\end{lemma}

\begin{proof}
  We determine the cocycles and coboundaries of $f+w\omega$ directly.
  Every element of $\Lambda(V\oplus\mathbb Cw)$ has the form $u+wv$ with $u,v\in\Lambda V$, and its product with $f+w\omega$ is $fu+w(\omega u-fv)$.
  Thus $u+wv$ is a cocycle if and only if $fu=0$ and $\omega u=fv$.
  Such a $v$ exists for a given cocycle $u$ if and only if the class of $u$ lies in the kernel of $\omega$.
  The map that takes $u+wv$ to the class of $u$ therefore induces the surjection in Eq.~\eqref{eq:exact}.

  It remains to determine the kernel of this surjection.
  If the class of $u$ vanishes, subtracting a coboundary from $u+wv$ leaves a cocycle $wv'$ with $fv'=0$.
  The element $wv'$ is itself a coboundary if and only if $v'=\omega u'-fv''$ for some $u',v''$ with $fu'=0$, that is, if and only if the class of $v'$ lies in the image of $\omega$.
  The kernel of the surjection is therefore the cokernel in Eq.~\eqref{eq:exact}.
\end{proof}

Whether two systems can be joined to obtain a cubic concentrated at $\ell=\pm1$ depends on a bilinear form constructed from their cohomology.
We denote a system and its vector space by a single letter $A$, and write $f_A$ for its cubic, $H^\ell(A)=H^\ell(f_A)$, and $H(A)=\bigoplus_\ell H^\ell(A)$.
When $\dim A$ is odd, set $L_A=H^{-1}(A)$, so that $H^1(A)=L_A^*$ by duality.
Let $A$ and $B$ be two systems with an odd number of variables.
A \emph{mixed form} is an element $\omega\in A\otimes B\subset\Lambda^2(A\oplus B)$.
It is a sum of products of one vector from $A$ and one from $B$, so multiplication by $\omega$ raises $\ell$ by two in each factor of $H(A)\otimes H(B)$ and induces a linear map \begin{equation} T_{AB}(\omega):L_A\otimes L_B\longrightarrow L_A^*\otimes L_B^*. \label{eq:T} \end{equation}
Equivalently, $T_{AB}(\omega)$ is a bilinear form on $L_A\otimes L_B$, which is nondegenerate if and only if this map is invertible.
We write $P(a,b)$ for the statement that there exist systems $A,B$ in $4a-1$ and $4b-1$ variables, both concentrated at $\ell=\pm1$, and a mixed form $\omega$ for which $T_{AB}(\omega)$ is invertible.

To prove $P(1,1)$, we give a mixed form for two triples for which this map is invertible.
For a triple $A$, the space $H^{-1}(A)$ is spanned by $e_1,e_2,e_3$, so $L_A=A$.
Let $(e_i)$ and $(e'_i)$ be the bases of the two triples and take $\tau=\sum_{i=1}^3 e_i e'_i$.
If we write the elements of $L_A\otimes L_B$ as $3\times3$ matrices $N$, the map $T_{AB}(\tau)$ is given, up to sign, by \begin{equation} N\longmapsto\tr(N)I-N^{\mathsf T}. \label{eq:triple} \end{equation}
The trace of $\tr(N)I-N^{\mathsf T}$ is $2\tr(N)$.
If this matrix vanishes, then $\tr(N)=0$ and hence $N=0$, so $T_{AB}(\tau)$ is invertible.

\begin{lemma}\label{lem:join}
  Let $a,b\geq1$, and suppose that $P(a,b)$ holds.
  Then a generic cubic in $4(a+b)-1$ variables is concentrated at $\ell=\pm1$.
  If generic cubics in $4a+3$ and in $4b+3$ variables are also concentrated at $\ell=\pm1$, then $P(a+1,b+1)$ holds.
\end{lemma}

\begin{proof}
  The first assertion follows from Lemma~\ref{lem:cone}.
  Take $A,B,\omega$ as in $P(a,b)$.
  By Eq.~\eqref{eq:product}, the cubic $f_A+f_B$ is concentrated at $\ell=0,\pm2$, and its cohomology at $\ell=-2$ is $L_A\otimes L_B$.
  Multiplication by $\omega$ maps this space isomorphically onto the cohomology at $\ell=2$, since $T_{AB}(\omega)$ is invertible.
  The cokernel and the kernel in Eq.~\eqref{eq:exact} therefore vanish for $f_A+f_B+w\omega$ at every $\ell\leq-3$.
  The cohomology of $f_A+f_B+w\omega$ thus vanishes for $\ell\leq-3$ and, by duality, for $\ell\geq3$.
  This cubic has $4(a+b)-1$ variables, and by Eq.~\eqref{eq:rank} the cohomology of a generic cubic also vanishes for $|\ell|\geq3$.
  Since $\ell$ is odd, a generic cubic is concentrated at $\ell=\pm1$.

  For the second assertion, we construct two larger systems and a mixed form for which the map in Eq.~\eqref{eq:T} is invertible.
  Take the direct sum of each of $A$ and $B$ with a triple and a free variable.
  Each enlarged system is a direct sum of three factors, and we group the six factors into three pairs, namely $A$ and $B$, the two triples, and the two free variables.
  As the mixed form of the enlarged systems, take the sum of $\omega$, the form $\tau$ for the two triples, and the product of the two free variables.
  Each of its three terms acts on one pair of factors and defines a nondegenerate bilinear form on the corresponding tensor product.
  The terms have even degree, so their actions commute.

  To show that the bilinear form for the enlarged systems is nondegenerate, we decompose their cohomology into summands.
  All factors are concentrated at $\ell=\pm1$.
  The cohomology of an enlarged system at $\ell=-1$ is thus the sum of three summands, in which one factor has $\ell=1$ and the other two have $\ell=-1$.
  We label each summand by the position of the factor with $\ell=1$.
  Similarly, we label the three summands at $\ell=1$ by the position of the factor with $\ell=-1$.
  The summands of the tensor product are then labeled by pairs $(i,j)$, where $i$ refers to the enlarged $A$ and $j$ to the enlarged $B$.

  The action of the mixed form on a summand depends on whether its two labels are equal.
  Suppose first that $i\neq j$.
  In the $i$th and $j$th pairs one factor already has $\ell=1$, so the corresponding terms of the mixed form act by zero.
  Only the term for the pair other than the $i$th and $j$th acts, and it maps the summand isomorphically onto the summand with labels $(j,i)$.
  Suppose next that $i=j$.
  Then both factors of the $i$th pair have $\ell=1$, which we write as $\ell=(1,1)$, and the other two pairs are at $\ell=(-1,-1)$.
  The term of the mixed form for either of these two pairs raises that pair to $\ell=(1,1)$, and the resulting summand is labeled by the pair that remains at $\ell=(-1,-1)$.
  Identify the space at $\ell=(-1,-1)$ with that at $\ell=(1,1)$ for each pair by its nondegenerate form.
  The mixed form then maps each of the three summands with equal labels to the other two by the identity, so its matrix is \begin{equation} \begin{pmatrix}0&I&I\\ I&0&I\\ I&I&0\end{pmatrix}. \label{eq:blocks} \end{equation}
  This matrix has eigenvalues $2$ and $-1$, so the bilinear form for the enlarged systems is nondegenerate.

  The cohomology of the enlarged systems at $\ell=\pm3$ may be nonzero, so we replace their cubics by generic ones close to them.
  The cohomology of the enlarged systems vanishes for $|\ell|>3$, and the contributions of $\ell=\pm3$ cancel in Eq.~\eqref{eq:index}.
  The dimensions at $\ell=\pm1$ are therefore equal to those of generic cubics, which are concentrated at $\ell=\pm1$ by hypothesis.
  At $\ell=\pm1$ the two ranks in Eq.~\eqref{eq:rank} cannot decrease under a small deformation, and their sum cannot increase because the dimension is already minimal.
  Both ranks are thus constant near the enlarged systems, and by Gaussian elimination we obtain bases of the cohomology at $\ell=\pm1$ that vary continuously with the cubic.
  The matrix of the bilinear form in these bases depends continuously on the cubics, so it stays invertible for all generic cubics sufficiently close to the enlarged ones.
  Such cubics exist because the generic cubics are dense, and they are concentrated at $\ell=\pm1$, which proves $P(a+1,b+1)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}

We prove Theorem~\ref{thm:main} by applying Lemma~\ref{lem:join} repeatedly, starting from pairs of small systems.
If we start from $P(1,1)$, we obtain only the statements $P(a,a)$ and hence only cubics in $8a-1$ variables.
To obtain cubics in $4k-1$ variables with $k$ odd, we also start from $P(2,3)$, which we prove by giving an explicit example.

\begin{lemma}\label{lem:seed}
  The statement $P(2,3)$ holds.
\end{lemma}

\begin{proof}
  We give an explicit pair of systems $A$ and $B$ in seven and eleven variables.
  Denote their variables by $e_0,e_1,\ldots,e_6$ and $e'_0,e'_1,\ldots,e'_{10}$, and abbreviate $e_i e_j e_k$ by $e_{ijk}$ and $e'_i e'_j e'_k$ by $e'_{ijk}$.
  The cubic of $A$ is obtained by joining two triples through $e_0$, \begin{equation} f_A=e_{123}+e_{456}+e_0(e_1e_4+e_2e_5+e_3e_6). \label{eq:fA} \end{equation}
  For $B$ we take \begin{align} f_B={}&-2e'_{016}-2e'_{027}+e'_{049}-e'_{0,5,10}\notag\\ &-e'_{128}-e'_{139}-2e'_{1,4,10}-2e'_{2,3,10}\notag\\ &+2e'_{367}-2e'_{468}-2e'_{569}-2e'_{578}. \label{eq:fB} \end{align}

  Both systems are concentrated at $\ell=\pm1$.
  The ranks $r_p$ in the degrees with $\ell<-1$ are $1,7,21$ for $f_A$, where $p=0,1,2$, and $1,11,55,164,319$ for $f_B$, where $p=0,1,2,3,4$.
  By Eq.~\eqref{eq:rank} the cohomology therefore vanishes for $\ell<-1$, and by duality it also vanishes for $\ell>1$.
  From Eq.~\eqref{eq:index} we then obtain $\dim L_A=27$ and $\dim L_B=243$.

  As the mixed form we take \begin{align} \omega={}&e_0(e'_8-e'_1)-e_1(e'_9+e'_5)-e_2e'_{10}\notag\\ &-e_3e'_7-e_4e'_0+e_5(e'_5+e'_1-e'_2)-e_6e'_2. \label{eq:omega} \end{align}
  Let $x_i$ and $y_j$ be cocycles with integer coefficients that represent bases of $L_A$ and $L_B$.
  In the basis of $L_A\otimes L_B$ represented by the products $x_i y_j$, the bilinear form $T_{AB}(\omega)$ is given by the integer matrix \begin{equation} M_{ij,kl}=\topc{x_i y_j\,\omega\,x_k y_l}. \label{eq:seedmatrix} \end{equation}
  For a suitable choice of the cocycles, $M$ has rank $27\cdot243=6561$ modulo three.
  It is therefore invertible over $\mathbb C$, which proves $P(2,3)$.
  The ranks of $f_A$, $f_B$, and $M$ were computed exactly by computer (see Appendix~\ref{app:lean} for their verification in Lean).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
  We prove by induction on $k$ that a generic cubic in $4k-1$ variables is concentrated at $\ell=\pm1$.
  The case $k=1$ is given by a triple, and the cases $k=2,3$ by the systems in Lemma~\ref{lem:seed}.
  For $k\geq4$, start with $P(1,1)$ if $k$ is even and with $P(2,3)$ if $k$ is odd.
  Apply Lemma~\ref{lem:join} to increase both arguments of $P(a,b)$ by one until their sum is $k$.
  Both arguments remain smaller than $k$, so the hypothesis on generic cubics in the lemma holds by induction.
  The first assertion of Lemma~\ref{lem:join} now shows that a generic cubic in $4k-1$ variables is concentrated at $\ell=\pm1$, which completes the induction.
  Together with the reduction given after Theorem~\ref{thm:main}, this proves the theorem.
\end{proof}

\subsection{Ranks and the Hilbert series}

By taking the direct sum of a system in $4k$ variables and a free variable, we also obtain a restriction on the cohomology for $n\equiv1\pmod4$ from Theorem~\ref{thm:main}.
We state this restriction in the following corollary, together with the ranks and the Hilbert series for all $n$.

\begin{corollary}\label{cor:ranks}
  Let $n\geq1$, and let $f\in\Lambda^3\mathbb C^n$ be generic.
  Then $H^\ell(f)=0$ for $|\ell|>3$, so $\operatorname{Ann}(f)_p=(f)_p$ for $p<(n-3)/2$.
  For $2p\leq n-3$, \begin{equation} r_p+\dim H^{2p-n}(f)=\sum_{j\geq0}(-1)^j\binom n{p-3j}, \label{eq:allranks} \end{equation} where binomial coefficients with negative lower index vanish.
  The ranks with $2p>n-3$ follow from $r_p=r_{n-3-p}$, and the Hilbert series is \begin{equation} \operatorname{Hilb}_{E/(f)}(t)=\frac{(1+t)^n+t^3h_f(t)}{1+t^3}, \label{eq:hilbert} \end{equation} where $h_f(t)=\sum_p\dim H^{2p-n}(f)t^p$.
\end{corollary}

\begin{proof}
  We first prove the vanishing for $|\ell|>3$.
  For $n\not\equiv1\pmod4$ it follows from Theorem~\ref{thm:main}, and for $n=1$ it is immediate.
  For $n=4k+1\geq5$, take the direct sum of a generic system in $4k$ variables and a free variable.
  By Eq.~\eqref{eq:product}, the resulting system is concentrated at $\ell=\pm1,\pm3$, so the cohomology of a generic cubic vanishes for $|\ell|>3$.

  The ranks and the Hilbert series follow from this vanishing and Eq.~\eqref{eq:rank}.
  To obtain the ranks, write Eq.~\eqref{eq:rank} as $r_p+\dim H^{2p-n}(f)=\binom np-r_{p-3}$.
  For $2p\leq n-3$ the cohomology vanishes in every degree below $p$ that differs from $p$ by a multiple of three.
  Applying this relation repeatedly to the last term, we obtain Eq.~\eqref{eq:allranks}.
  For the Hilbert series, multiply $\dim(E/(f))_p=\binom np-r_{p-3}$ by $t^p$, sum over $p$, and eliminate $\sum_p r_p t^p$ using Eq.~\eqref{eq:rank}.
\end{proof}

For cubics with $n\not\equiv1\pmod4$, the conjecture of Moreno-Soc\'ias and Snellman follows from Corollary~\ref{cor:ranks}.
By Theorem~\ref{thm:main}, the polynomial on the last line of Eq.~\eqref{eq:index} is equal to $h_f(t)$, not only congruent to it modulo $1+t^3$.
Substituting it in Eq.~\eqref{eq:hilbert}, we obtain the series conjectured in Ref.~\cite[Conjecture~6.2]{Moreno}, in the form given in Ref.~\cite[Proposition~5.1]{Lundqvist}.

\section{Cohomology at \texorpdfstring{$\ell=\pm3$}{l = +3 and -3}}\label{sec:exceptional}

For a generic cubic $f\in\Lambda^3\mathbb C^n$ with $n\equiv1\pmod4$, the spaces $H^3(f)$ and $H^{-3}(f)$ can also be nonzero.
By duality they have equal dimension, which we denote by $b_n$.
We first show that $b_n$ is odd for $n\geq5$ and express the Hilbert series of $E/(f)$ in terms of $b_n$.
We then determine $b_n$ through $n=29$.

\subsection{Parity of \texorpdfstring{$b_n$}{b\_n}}

Although $b_n$ cannot be determined from the indices, we can determine its parity.
When $n=4k+1$, the values $\ell=\pm3$ correspond to $p=2k-1$ and $p=2k+2$, which differ by three.
Their contributions therefore cancel in Eq.~\eqref{eq:index}.
Kanazawa and Wettig~\cite[Sec.~6.2]{Kanazawa} showed, using Kramers degeneracy, that for $k\geq1$ there are at least two BPS states beyond those required by the indices.
For $n=4k+1$ the matrix of $f:E_{2k-1}\to E_{2k+2}$ is alternating in suitable bases and hence has even rank~\cite[Proposition~2.2]{Lundqvist}, which explains the additional states for $n=5$~\cite[Sec.~2.2]{Vegh}.
To determine the parity of $b_n$ for all $k$, we show that $H^{-3}(f)$ is the kernel of an alternating form on a space of odd dimension.

\begin{theorem}\label{thm:odd}
  Let $n=4k+1$ with $k\geq0$, and let $f\in\Lambda^3\mathbb C^n$ be generic.
  Then $H^\ell(f)=0$ unless $\ell\in\{\pm1,\pm3\}$, the spaces $H^1(f)$ and $H^{-1}(f)$ have dimension $9^k$, and $H^3(f)$ and $H^{-3}(f)$ have dimension $b_n$.
  The values $\ell=-3,-1,1,3$ correspond to the exterior degrees $p=2k-1,2k,2k+1,2k+2$, respectively.
  Here $b_1=0$, and $b_n$ is odd for $k\geq1$.
\end{theorem}

\begin{proof}
  The vanishing follows from Corollary~\ref{cor:ranks}, and the dimensions at $\ell=\pm1$ follow from Eq.~\eqref{eq:index}.
  For $n=1$ the only cubic is zero and $b_1=0$, so let $k\geq1$.
  To determine the parity of $b_n$, we first express $H^{-3}(f)$ as the kernel of a map between cohomology spaces.
  Choose a variable $w$ and write $f=g+w\omega$, where the cubic $g$ and the two-form $\omega$ involve only the other $4k$ variables.
  The pairs $(g,\omega)$ with $g$ generic and those with $f$ generic both form nonempty Zariski open sets.
  These sets intersect, so we may take both $g$ and $f$ generic.
  Since $g$ is concentrated at $\ell=0,\pm2$ by Theorem~\ref{thm:main}, the cokernel in Lemma~\ref{lem:cone} vanishes at $\ell=-3$, and we obtain \begin{equation} H^{-3}(f)\simeq\ker\bigl(\omega:H^{-2}(g)\to H^2(g)\bigr). \label{eq:edgekernel} \end{equation}

  The dimension of this kernel is odd.
  By duality the kernel is the radical of the bilinear form $(u,v)\mapsto\topc{u\omega v}$ on $H^{-2}(g)$, that is, the space of all $v$ with $\topc{u\omega v}=0$ for every $u$.
  The form is alternating because $u$ and $v$ have odd degree $2k-1$, so its rank is even.
  It is defined on a space of odd dimension $3^{2k-1}$, so the dimension $b_n$ of its radical is odd.
  By duality, $H^3(f)$ has dimension $b_n$ as well.
\end{proof}

For $n\equiv1\pmod4$ with $n\geq5$, the lower bound given by the indices is not attained.
The total dimension $\sum_\ell\dim H^\ell(f)$ exceeds the lower bound $\sum_s|I_s|$ by $2b_n$, which is the total dimension at $\ell=\pm3$.
In the Hilbert series, $b_n$ enters only the coefficient of $t^{2k+2}$.
For $k\geq1$ the contribution of $\ell=\pm3$ to $h_f(t)$ is $b_n t^{2k-1}(1+t^3)$, whose factor $1+t^3$ cancels the denominator in Eq.~\eqref{eq:hilbert}.
We therefore obtain \begin{equation} \operatorname{Hilb}_{E/(f)}(t)=\frac{(1+t)^n+9^k t^{2k+3}(1+t)}{1+t^3}+b_n t^{2k+2}. \label{eq:hilbertodd} \end{equation}

From this formula we can show that the lower bound of Lundqvist and Nicklasson on the Hilbert series~\cite[Proposition~5.1]{Lundqvist} holds coefficientwise for every cubic.
For $n\not\equiv1\pmod4$ their bound is equal to the Hilbert series for generic $f$ (see Sec.~\ref{sec:ordinary}), and for $n=4k+1$ with $k\geq1$ it is given by Eq.~\eqref{eq:hilbertodd} with $b_n$ replaced by one.
Since $b_{4k+1}\geq1$ for $k\geq1$, the Hilbert series for generic $f$ satisfies the bound coefficientwise.
For an arbitrary cubic the ranks $r_p$ are at most those for generic cubics, so the coefficients of its Hilbert series are at least those for generic cubics and also satisfy the bound.
This answers Question~6.5 of Ref.~\cite{Lundqvist} for cubics.

\subsection{Values of \texorpdfstring{$b_n$ for $n\leq29$}{b\_n for n up to 29}}

To prove $b_n=1$ for a given $n=4k+1$ with $k\geq1$, it suffices to find one cubic $f$ with $\dim H^{-3}(f)\leq1$, since $b_n$ is odd and at most $\dim H^{-3}(f)$.
We start with the direct sum of three systems, for which $H^{\pm3}$ is large, and add a cubic that reduces the dimensions of $H^3$ and $H^{-3}$ by equal amounts.

This reduction is at least the rank of the map that the added cubic induces on cohomology.
For $f,h\in\Lambda^3\mathbb C^n$, multiplication by $h$ induces a map $\bar h:H^{-3}(f)\to H^3(f)$ since $fh=-hf$.
For generic $s\in\mathbb C$ we have \begin{equation} \dim H^{-3}(f+sh)\leq\dim H^{-3}(f)-\rk\bar h. \label{eq:perturb} \end{equation}
To prove this, let $p=(n-3)/2$ be the degree corresponding to $\ell=-3$.
Choose elements of $E_p$ whose products with $f$ form a basis of the coboundaries in $E_{p+3}$, and cocycles in $E_p$ whose products with $h$ represent a basis of $\operatorname{im}\bar h$.
Multiply all of them by $f+sh$, and divide the products with the cocycles by $s$.
At $s=0$ the resulting vectors are the chosen basis of the coboundaries together with representatives of a basis of $\operatorname{im}\bar h$, so they are linearly independent.
They remain independent for generic $s$, so on $E_p$ the rank of multiplication by $f+sh$ exceeds that of multiplication by $f$ by at least $\rk\bar h$.
On $E_{p-3}$ the rank of multiplication by $f+sh$ for generic $s$ is at least that of multiplication by $f$, and Eq.~\eqref{eq:perturb} follows from Eq.~\eqref{eq:rank}.

Next we apply this bound to a direct sum of three systems, for which the induced map can be written in terms of matrices for the individual systems.
Take systems $A,B,C$ in $4a-1,4b-1,4c-1$ variables, respectively, each concentrated at $\ell=\pm1$, and choose bases $(e_i),(e'_j),(e''_i)$ of $A,B,C$.
For a vector $x$ in any of these spaces write $S_x:L\to L^*$ for multiplication by $x$, where $L$ is $L_A$, $L_B$, or $L_C$.
If the cocycles $u_i$ represent a basis of $L$, the entries of $S_x$ in dual bases are $\topc{u_i x u_j}$.
The matrix $S_x$ is alternating since the cocycles $u_i$ have odd degree.
A mixed form $\omega=\sum_{ij}\omega_{ij}e_i e'_j$ thus gives, up to an overall sign, the symmetric matrix \begin{equation} T_{AB}(\omega)=\sum_{ij}\omega_{ij}S_{e_i}\otimes S_{e'_j}. \label{eq:pairmatrix} \end{equation}
We can now bound $b_n$ by the corank of a matrix constructed from the three systems.
Here the corank of a square matrix is its order minus its rank, and the corank of a bilinear form is that of its matrix.

\begin{lemma}\label{lem:three}
  Let $A,B,C$ be systems in $4a-1,4b-1,4c-1$ variables, respectively, each concentrated at $\ell=\pm1$, and let $n=\dim A+\dim B+\dim C$.
  For any mixed forms $\omega_i\in A\otimes B$, one for each basis vector $e''_i$ of $C$, \begin{equation} b_n\leq\corank\sum_i T_{AB}(\omega_i)\otimes S_{e''_i}. \label{eq:tri} \end{equation}
  The bound remains valid without the assumption that $A,B,C$ are concentrated at $\ell=\pm1$, provided that $\dim L_A,\dim L_B,\dim L_C$ are equal to their values for generic cubics.
\end{lemma}

\begin{proof}
  We apply Eq.~\eqref{eq:perturb} to the direct sum of the three systems.
  Suppose first that $A,B,C$ are concentrated at $\ell=\pm1$, and let $f=f_A+f_B+f_C$.
  By Eq.~\eqref{eq:product}, $H^{-3}(f)$ is $L_A\otimes L_B\otimes L_C$ and $H^3(f)$ is its dual.
  The matrix in Eq.~\eqref{eq:tri} represents, up to sign, the map between these spaces induced by the cubic $h=\sum_i\omega_i e''_i$.
  By Eq.~\eqref{eq:perturb}, its corank is at least $\dim H^{-3}(f+sh)$ for generic $s$, and hence at least the generic dimension $b_n$.

  The bound extends to other systems by continuity.
  If $A,B,C$ are not all concentrated at $\ell=\pm1$, approximate them by generic systems, which are concentrated at $\ell=\pm1$ by Theorem~\ref{thm:main}.
  Since the dimensions of $L_A,L_B,L_C$ do not change, the bases of these spaces can be chosen continuously as in the proof of Lemma~\ref{lem:join}.
  A nonzero minor of the matrix then remains nonzero for sufficiently close generic systems, so the bound for these systems implies the bound for $A,B,C$.
\end{proof}

The matrix in Eq.~\eqref{eq:tri} is large, but for $C$ in three or seven variables its size can be reduced by a Schur complement.

\begin{corollary}\label{cor:grid}
  Let $A$ and $B$ be systems as in Lemma~\ref{lem:three}, set $m=\dim A+\dim B$, and suppose that $X=T_{AB}(\omega)$ is invertible for some mixed form $\omega$.
  For any two matrices $Y,Z$ that are also given by Eq.~\eqref{eq:pairmatrix} for some mixed forms, write $K_X(Y,Z)=YX^{-1}Z-ZX^{-1}Y$.
  Let $J_1,J_2,J_3$ be the $3\times3$ matrices $(J_i)_{jk}=\epsilon_{ijk}$, where $\epsilon_{ijk}$ is the Levi-Civita symbol.
  Then \begin{equation} b_{m+3}\leq\corank K_X(Y,Z). \label{eq:three} \end{equation}
  Moreover, \begin{equation} b_{m+7}\leq\corank\sum_{i,j=1}^3 J_i\otimes J_j\otimes K_X(Y_i,Z_j), \label{eq:seven} \end{equation} where the matrices $Y_i,Z_j$ are given by Eq.~\eqref{eq:pairmatrix} for arbitrary mixed forms.
\end{corollary}

\begin{proof}
  For the first bound let $C$ be a triple, for which the matrices $S_{e''_i}$ are the $J_i$ up to sign.
  With suitable signs and ordering of the three mixed forms, the matrix in Eq.~\eqref{eq:tri} becomes \begin{equation} \begin{pmatrix}0&X&Y\\-X&0&Z\\-Y^{\mathsf T}&-Z^{\mathsf T}&0\end{pmatrix}. \label{eq:schur} \end{equation}
  The submatrix formed by the first two rows and columns of blocks is invertible because $X$ is.
  Since $Y$ and $Z$ are symmetric, the Schur complement of this submatrix is $-K_X(Y,Z)$, which has the corank of the full matrix.
  This proves Eq.~\eqref{eq:three}.

  For the second bound let $C$ be the direct sum of two triples and a free variable.
  Then $\dim L_C=27$, which is the generic value in seven variables, so Lemma~\ref{lem:three} applies.
  As in Lemma~\ref{lem:join}, $L_C$ has three summands, which we label by the position of the factor with $\ell=1$.
  Multiplication by a vector in one factor pairs the two summands labeled by the other two factors.
  The matrix in Eq.~\eqref{eq:tri} therefore has the form~\eqref{eq:schur}, in which the block $X$ comes from the free variable, $Y$ from the second triple, and $Z$ from the first triple.
  Explicitly, $X$ is replaced by $I_3\otimes I_3\otimes X$, $Y$ by $\sum_j I_3\otimes J_j\otimes Z_j$, and $Z$ by $\sum_i J_i\otimes I_3\otimes Y_i$.
  The matrices that replace $Y$ and $Z$ are alternating instead of symmetric.
  This changes only signs in the Schur complement, which is equal to the matrix in Eq.~\eqref{eq:seven} up to an overall sign.
\end{proof}

\begin{theorem}\label{thm:edges}
  Let $b_n=\dim H^{\pm3}(f)$ for generic $f\in\Lambda^3\mathbb C^n$.
  For $5\leq n\leq29$ with $n\equiv1\pmod4$, \begin{equation} b_n=\begin{cases}3 & n=9,\\ 1 & \text{otherwise}. \end{cases} \label{eq:smallcounts} \end{equation}
\end{theorem}

\begin{proof}
  The cases $n\leq17$ follow from known Hilbert series.
  For $n=5,13,17$ the Hilbert series for generic $f$ attains the lower bound~\cite[Proposition~4.5]{Lundqvist}, so $b_n=1$ by Eq.~\eqref{eq:hilbertodd}.
  For $n=9$ the coefficient of $t^6$ is $4$~\cite[Proposition~4.4]{Lundqvist}.
  This coefficient is $1+b_9$ by Eq.~\eqref{eq:hilbertodd}, so $b_9=3$.

  For $n=21,25,29$ we apply Corollary~\ref{cor:grid} to two pairs of systems (see Appendix~\ref{app:finite} for the cubics and mixed forms).
  The first pair consists of systems in seven and eleven variables, and the second of two systems in eleven variables.
  For both pairs the matrices in Eqs.~\eqref{eq:three} and~\eqref{eq:seven} have corank at most one by Table~\ref{tab:checks}.
  Since $m=18$ for the first pair and $m=22$ for the second, we obtain bounds on $b_{21},b_{25}$ from the first pair and on $b_{25},b_{29}$ from the second.
  Hence $b_n\leq1$ for $n=21,25,29$, and $b_n=1$ because $b_n$ is odd.
\end{proof}

The values for $n\leq17$ agree with those found numerically by Kanazawa and Wettig~\cite[Appendix~B]{Kanazawa}.

\section{Bounds for large \texorpdfstring{$n$}{n}}\label{sec:bounds}

In this section we bound $b_n$ for all $n=4k+1$ relative to the dimension $9^k$ of $H^{\pm1}(f)$.
Set $\rho_k=b_n/9^k$, which is the ratio of the dimensions of $H^3(f)$ and $H^1(f)$ for generic $f$.
The cohomology at $\ell=\pm3$ is then a fraction $\rho_k/(1+\rho_k)$ of the total dimension.
To bound $\rho_k$, we estimate how the corank of the bilinear form in Eq.~\eqref{eq:T} changes when the two systems are enlarged as in Lemma~\ref{lem:join}.
We first derive an inequality that is linear in these coranks and in $\rho_k$, and then improve it by a term quadratic in $\rho_k$, which implies $\rho_k\to0$.

\subsection{Recursive bounds}

We bound $\rho_k$ together with the corank of the bilinear form in Eq.~\eqref{eq:T} for two generic systems.
Take systems $F,G$ with generic cubics in $4a+1$ and $4b-1$ variables, where $a\geq0$ and $b\geq1$.
For a generic mixed form $\omega$ put $T=T_{FG}(\omega)$ and let \begin{equation} \delta_{a,b}=\frac{\corank T}{\dim L_F\dim L_G}. \label{eq:delta} \end{equation}

\begin{lemma}\label{lem:uniform}
  For $a\geq0$ and $b\geq1$, we have $\delta_{0,b}=1/3$ and \begin{equation} 3\max\{\rho_{a+b},\delta_{b,a+1},\delta_{a+1,b+1}\}\leq\delta_{a,b}+2\rho_a. \label{eq:step} \end{equation}
\end{lemma}

\begin{proof}
  Write $d=\dim L_F=9^a$, $e=\dim L_G=9^b/3$, and $r=b_{4a+1}=d\rho_a$.

  \emph{The value of $\delta_{0,b}$.}
  When $a=0$, $F$ is a free variable and $T$ is multiplication by a generic vector in $G$.
  Take this vector as the variable $w$ in Lemma~\ref{lem:cone}, and consider the system in $4b-2$ variables obtained from $G$ by setting $w=0$.
  For generic $G$ this system is generic as well, so it is concentrated at $\ell=0,\pm2$ by Theorem~\ref{thm:main}.
  From Eq.~\eqref{eq:exact}, the space $H^0$ of this system is a quotient of $L_G$, and multiplication by $w$ embeds it in $L_G^*$.
  The map $T$ is the composition of the quotient map and this embedding.
  Its rank is therefore $\dim H^0=2e/3$, which gives $\delta_{0,b}=1/3$.

  \emph{The bound on $\rho_{a+b}$.}
  Join $F$ and $G$ through one new variable, using the form $\omega$.
  The dimensions of the cohomology of $f_F+f_G$ at $\ell=-4$ and $\ell=-2$ are $re$ and $(d+r)e$, respectively.
  The map induced by $\omega$ from $\ell=-2$ to $\ell=2$ contains $T$ as a block, so its rank is at least $\rk T$.
  Adding the dimensions of the cokernel and the kernel in Lemma~\ref{lem:cone} at $\ell=-3$, we obtain \begin{equation} b_{4(a+b)+1}\leq re+(d+r)e-\rk T=\corank T+2re. \label{eq:edgecount} \end{equation}
  Dividing by $9^{a+b}=3de$, we obtain the bound on $\rho_{a+b}$ in Eq.~\eqref{eq:step}.

  \emph{The bilinear form for the enlarged systems.}
  For the two bounds on $\delta$, we take the direct sum of each of $F$ and $G$ with two free variables or with a free variable and a triple.
  With two free variables on each side, the enlarged $G$ has $4b+1$ variables and the enlarged $F$ has $4a+3$, so the roles of the two systems are exchanged and the indices become $(b,a+1)$.
  With a free variable and a triple on each side, the indices become $(a+1,b+1)$.
  As in Lemma~\ref{lem:join}, group the factors into three pairs, with $F$ and $G$ as the first pair, and use the sum of $\omega$ and the mixed forms used there for a pair of free variables or a pair of triples.
  We first restrict the bilinear form to the direct sum of the nine summands considered in the proof of Lemma~\ref{lem:join}, in which every factor has $\ell=\pm1$.
  We call this direct sum the retained space and denote its dimension by $N$.

  The corank of the form on the retained space can be computed from that of $T$.
  For unequal labels there are six maps between summands.
  Four of them are invertible, and the other two act by $T$ on the first pair.
  For equal labels, identify the spaces at $\ell=(-1,-1)$ and $(1,1)$ for each new pair by its nondegenerate form, but keep $L_F\otimes L_G$ and $L_F^*\otimes L_G^*$ separate for the first pair.
  Suppressing the identity on the new factors, we obtain in place of Eq.~\eqref{eq:blocks} the matrix \begin{equation} \begin{pmatrix}0&I&I\\ I&0&T\\ I&T&0\end{pmatrix}. \label{eq:enlarged} \end{equation}
  Its kernel consists of the vectors $(0,v,-v)$ with $Tv=0$.
  The nine summands have equal dimensions.
  The two maps acting by $T$ and the matrix in Eq.~\eqref{eq:enlarged} each contribute $\delta_{a,b}$ times the dimension of one summand to the corank.
  The corank of the form on the retained space is therefore $(3\delta_{a,b}/9)N=\delta_{a,b}N/3$.

  \emph{Comparison with generic systems.}
  By Theorems~\ref{thm:main} and~\ref{thm:odd}, $N$ is equal to the dimension of the tensor product of the spaces $H^{-1}$ for generic systems of the enlarged sizes.
  For the enlarged systems themselves this tensor product may be larger, because the cohomology of the enlarged $F$ at $\ell=-1$ also contains the summand whose three factors have $\ell=-3,1,1$.
  The dimension of this summand is $r/(3d)=\rho_a/3$ times the total dimension of the three retained summands of the enlarged $F$.
  The full tensor product thus has dimension $N(1+\rho_a/3)$.

  The cohomology of generic systems can be compared with this tensor product by taking a limit.
  Fix Hermitian inner products on the exterior algebras for which different exterior degrees are orthogonal.
  Each cohomology class then has a unique representative annihilated by the adjoint of multiplication by the cubic.
  Take a sequence of generic systems that converges to the enlarged ones, and choose orthonormal bases of these spaces of representatives.
  After passing to a subsequence, the bases converge.
  The limits remain orthonormal and are annihilated by multiplication by the limiting cubic and by its adjoint, so they represent linearly independent classes of the enlarged systems.
  In the full tensor product they span a subspace of dimension $N$ and hence of codimension $N\rho_a/3$.

  We can now bound the corank of the bilinear form for generic systems.
  The bilinear form on the full tensor product has rank at least $N(1-\delta_{a,b}/3)$, since this is its rank on the retained space.
  Restricting the form to the limiting subspace amounts, in a suitable basis, to deleting $N\rho_a/3$ rows and as many columns, which lowers the rank by at most $2N\rho_a/3$.
  The restricted form is the limit of the bilinear forms for the generic systems, taken along the chosen subsequence.
  A nonzero minor of the restricted form is therefore also nonzero for all but finitely many systems in this subsequence.
  Since the corank is the smallest possible for generic systems and mixed forms, it is at most $N(\delta_{a,b}+2\rho_a)/3$, which proves both bounds on $\delta$.
\end{proof}

Combining Lemma~\ref{lem:uniform} with the exact values in Theorem~\ref{thm:edges}, we obtain an explicit bound.

\begin{corollary}\label{cor:finitebound}
  For $k\geq8$ and $j=\min\{7,\lfloor k/2\rfloor\}$, \begin{equation} \rho_k\leq\frac{16/9-3^{-j}}{3^{j+1}}. \label{eq:bound} \end{equation}
\end{corollary}

\begin{proof}
  The bound follows by applying Lemma~\ref{lem:uniform} repeatedly.
  Setting $a=0$ in Eq.~\eqref{eq:step} and using $\rho_0=0$, we obtain $\delta_{1,b}\leq1/9$ for every $b\geq1$.
  Start from the indices $(1,k-2j+1)$ and increase both by one until they reach $(j,k-j)$.
  Applying the bound on $\delta_{a+1,b+1}$ in Eq.~\eqref{eq:step} at each step and the bound on $\rho_{a+b}$ at the end, we obtain \begin{equation} \rho_k\leq\frac{1}{3^{j+1}}\left(\frac13+2\sum_{i=1}^j\frac{b_{4i+1}}{3^i}\right). \label{eq:iterate} \end{equation}
  Since $j\leq7$, all values $b_{4i+1}$ in this sum are given by Eq.~\eqref{eq:smallcounts}, and substituting them we obtain Eq.~\eqref{eq:bound}.
\end{proof}

\subsection{Decay of \texorpdfstring{$b_n/9^k$}{b\_n/9\textasciicircum k}}

We cannot conclude $\rho_k\to0$ from Lemma~\ref{lem:uniform} alone, because Eq.~\eqref{eq:step} is also satisfied if $\rho$ and $\delta$ are constant and equal for all positive indices.
In the proof of the bound on $\rho_{a+b}$, we estimated the rank of the map induced by $\omega$ by that of its block $T$ and ignored the other entries.
We now enlarge each system by two variables before joining them.
Part of the kernel of the corresponding block then has nonzero products with cohomology classes outside the tensor product of the two spaces $H^{-1}$.
This increases the rank and improves the bound by a term proportional to $\rho_a\rho_b$.

\begin{lemma}\label{lem:gain}
  For $a,b\geq1$, \begin{equation} 9\rho_{a+b+1}\leq\delta_{a,b}+2\rho_a+6\rho_b-2\rho_a\rho_b. \label{eq:gain} \end{equation}
\end{lemma}

\begin{proof}
  Let $F,G,\omega$ and $d,e,r$ be as in Lemma~\ref{lem:uniform}.

  \emph{The enlarged systems.}
  Add free variables $u,v$ to $G$ to form $F'$, which has $4b+1$ variables.
  Add variables $x,y$ to $F$, and let $G'$ be the resulting system in $4a+3$ variables with a generic cubic that reduces to $f_F$ when $x=y=0$ and is close to $f_F$.
  Such cubics exist because, for generic $F$, the product of minors in Sec.~\ref{sec:intro} remains a nonzero polynomial in the coefficients of the terms containing $x$ or $y$.
  For $\omega'=\omega+ux+vy$, the bilinear form $T'=T_{F'G'}(\omega')$ satisfies \begin{equation} \corank T'\leq3de(\delta_{a,b}+2\rho_a). \label{eq:deformed} \end{equation}
  This follows from the proof of Lemma~\ref{lem:uniform} for two free variables on each side, with only the enlarged $F$ deformed.
  The system $F'$ can be kept fixed because $\dim L_{F'}$ already has its generic value $3e$.
  The dimension of $L_{G'}$ is $3d$.

  \emph{A subspace of the kernel of $T'$.}
  Add the variable $x$ to $F$ first, and then $y$.
  The domains of the maps that define the two cokernels in Lemma~\ref{lem:cone} lie at $\ell=-7$ and $\ell=-6$, respectively, where the cohomology vanishes.
  Multiplication by $x$ is therefore injective on $H^{-3}(F)$, and multiplication by $y$ is injective on its image.
  Multiplication by $xy$ thus embeds $H^{-3}(F)$ into $L_{G'}$.
  Both $x$ and $y$ annihilate the image.
  Moreover, $L_{F'}=L_G^*\oplus uL_G\oplus vL_G$, and every vector in $G$ annihilates $L_G^*=H^1(G)$ because $H^3(G)=0$.
  Every term of $\omega'$ contains $x$, $y$, or a vector in $G$, so \begin{equation} L_G^*\otimes xy H^{-3}(F)\subseteq\ker T'. \label{eq:visible} \end{equation}

  \emph{The space at $\ell=-2$.}
  Now take a sequence of generic systems that converges to $F'$, and take limits of representatives as in the proof of Lemma~\ref{lem:uniform}, passing to a subsequence.
  At $\ell=-1$ the limiting space is all of $L_{F'}$, since the dimensions agree.
  At $\ell=-3$ it is a subspace $S\subseteq H^{-3}(F')=L_G$ of dimension $s=b_{4b+1}=3e\rho_b$.
  For the direct sum with $G'$, the limiting space at $\ell=-2$ is therefore \begin{equation} (L_{F'}\otimes L_{G'})\oplus(S\otimes L_{G'}^*). \label{eq:limitspace} \end{equation}

  \emph{The rank after joining.}
  Join the systems through a final variable, using the two-form $\omega'+uv$.
  On the space in Eq.~\eqref{eq:limitspace} it defines an alternating form, which restricts to $T'$ on the first summand.
  Comparing the values of $\ell$ in the two factors, we find that only the term $uv$ pairs the first summand with the second.
  On the subspace in Eq.~\eqref{eq:visible}, this pairing is, up to sign, the tensor product of the natural pairing of $L_G^*$ with $S$, which has rank $s$, and that of $L_{G'}^*$ with $xy H^{-3}(F)$, which has rank $r$.
  Its rank is thus $sr$.
  Choose a complement of $\ker T'$ in the first summand.
  The form is nondegenerate on this complement, where it has rank $\rk T'$, so the whole space is the direct sum of the complement and its orthogonal space with respect to the form.
  The orthogonal space contains $\ker T'$, on which the form vanishes.
  Projecting the second summand to the orthogonal space along the complement does not change its pairing with $\ker T'$, since the complement is orthogonal to $\ker T'$.
  The pairing of $\ker T'$ with the orthogonal space therefore has rank at least $sr$.
  Hence the form has rank at least $2sr$ on the orthogonal space, and its total rank is at least $\rk T'+2sr$.

  \emph{Conclusion.}
  This lower bound on the rank also holds for all but finitely many generic systems in the subsequence that converges to $F'$.
  Apply Lemma~\ref{lem:cone} at $\ell=-3$ to such a system, $G'$, and the final variable.
  The cokernel has dimension $3ds$.
  The space at $\ell=-2$ has dimension $9de+3ds$, so the kernel has dimension at most $\corank T'+3ds-2sr$.
  The sum $\corank T'+6ds-2sr$ is an upper bound on $b_{4(a+b+1)+1}$.
  Dividing by $9^{a+b+1}=27de$ and using Eq.~\eqref{eq:deformed}, we obtain Eq.~\eqref{eq:gain}.
\end{proof}

\begin{theorem}\label{thm:bound}
  For $n=4k+1$ and generic $f\in\Lambda^3\mathbb C^n$, let $\rho_k=\dim H^3(f)/\dim H^1(f)=b_n/9^k$.
  As $k\to\infty$, $\rho_k=O(1/\log k)$.
  Hence the ratio of $\dim H^3(f)+\dim H^{-3}(f)$ to the total dimension $\sum_\ell\dim H^\ell(f)$ tends to zero.
\end{theorem}

\begin{proof}
  We bound $\rho_k$ and $\delta_{a,b}$ together by their supremum over large indices.
  Put $M_j=\sup\{\rho_k,\delta_{a,b}:k,a,b\geq j\}$ for $j\geq1$.
  Then $M_j\leq1$ by Eqs.~\eqref{eq:edgekernel} and~\eqref{eq:delta}, and $M_j>0$ because $b_{4j+1}$ is odd.
  We first bound $M_{2j+2}$ in terms of $M_j$.
  For $k\geq2j+1$, write $k=a+b+1$ with $a,b\geq j$ and apply Eq.~\eqref{eq:gain}.
  The right-hand side is nondecreasing in $\delta_{a,b}$, $\rho_a$, and $\rho_b$ on $[0,1]^3$, so each of them may be replaced by $M_j$, and hence $\rho_k\leq M_j-2M_j^2/9$.
  For $a,b\geq2j+2$, this bound applies to $\rho_{a-1}$, and from Eq.~\eqref{eq:step} we obtain \begin{equation} 3\delta_{a,b}\leq\delta_{a-1,b-1}+2\rho_{a-1}\leq3M_j-\frac49M_j^2. \label{eq:deltastep} \end{equation}
  Combining the two estimates, we obtain $M_{2j+2}\leq M_j-4M_j^2/27$.

  From this inequality we can derive $M_j=O(1/\log j)$.
  When $j$ is replaced by $2j+2$, the inverse $1/M_j$ increases by at least $4/27$.
  Starting at $j=1$, we reach $j=3\cdot2^r-2$ after $r$ steps.
  Since $M_j$ is nonincreasing in $j$, it follows that $\rho_k\leq M_k=O(1/\log k)$.
\end{proof}

From these inequalities we also obtain explicit bounds beyond the range of Theorem~\ref{thm:edges}.
For example, starting from $\delta_{0,1}=1/3$ and applying the bound on $\delta_{b,a+1}$ in Eq.~\eqref{eq:step} repeatedly, we obtain $\delta_{3,4}\leq35/3^7$.
Substituting this value in Eq.~\eqref{eq:gain}, we obtain $b_{33}\leq43\cdot3^7-2=94\,039$.

\section{Open problem}\label{sec:outlook}

It is not known whether $b_n$ remains bounded as $n\to\infty$.
By Theorem~\ref{thm:bound} the ratio of $b_n$ to the total dimension of the cohomology tends to zero, but $b_n$ itself may still grow without bound.
Among the cases in Theorem~\ref{thm:edges}, however, only $b_9$ is larger than one, the smallest value allowed by parity.
We therefore propose the following conjecture, which concerns Question~6.1 of Ref.~\cite{Lundqvist} for cubics with $n\geq33$.

\begin{conjecture}
  Let $n=4k+1$ with $k\geq8$, and let $f\in\Lambda^3\mathbb C^n$ be generic.
  Then $\dim H^3(f)=\dim H^{-3}(f)=1$.
\end{conjecture}

The conjecture can be stated in terms of Pfaffians.
By Eq.~\eqref{eq:edgekernel}, a cubic $g$ in $4k$ variables and a two-form $\omega$ define an alternating form on a space of odd dimension $3^{2k-1}$ when $g$ is generic, and the corank of this form is $b_{4k+1}$ for a generic pair $(g,\omega)$.
The conjecture thus holds if and only if, for each $k\geq8$, the matrix of this form has a principal submatrix of order $3^{2k-1}-1$ with nonzero Pfaffian for some generic $g$ and some $\omega$.
The difficulty is that the entries of this matrix are far from independent.
Its order grows exponentially in $k$, but for fixed $g$ all its entries are determined by the $\binom{4k}{2}$ coefficients of $\omega$.
Such a submatrix need not exist, since for $n=9$ the Pfaffians of all principal submatrices of order $3^3-1=26$ vanish identically.

One possible approach to the conjecture is to extend the proof of $b_{25}=1$ by induction.
For two systems in eleven variables, there are three mixed forms whose matrices $X,Y,Z$ satisfy two conditions, namely that $X$ is invertible and that $\corank K_X(Y,Z)=1$ (see Appendix~\ref{app:finite}).
Suppose that these two conditions could be preserved when four variables are added to the smaller system, or to either one when their sizes agree.
The next pairs would have $(11,15)$ and $(15,15)$ variables, giving $b_{29}=1$ and $b_{33}=1$ by Eq.~\eqref{eq:three}, and continuing in this way would prove the conjecture.
However, the preservation of both conditions does not follow from Lemma~\ref{lem:join}, in which both systems are enlarged at once and only the invertibility of $X$ is preserved.
It does not follow from our proof of $b_{29}=1$ either, in which we applied Eq.~\eqref{eq:seven} to a pair of systems in eleven variables.

\appendix

\section{Formal verification of Theorem~\ref{thm:main}}\label{app:lean}

Theorem~\ref{thm:main} has been verified in the proof assistant Lean~\cite{Lean} with the library mathlib~\cite{mathlib}.
The theorem \nolinkurl{BPS.ordinary_table} states that the dimensions in Eq.~\eqref{eq:counts} hold for every generic $f$ if $n\geq2$ and $n\not\equiv1\pmod4$, and the sum of the dimensions is computed in \nolinkurl{BPS.ordinary_total}.
The existence of generic cubics, the statements $P(1,1)$ and $P(2,3)$, and the induction step are also proved in Lean.
In this appendix we explain how the ranks in the proof of Lemma~\ref{lem:seed} are verified and how the proof can be checked.

The ranks of $f_A$ and $f_B$ enter the proof of Lemma~\ref{lem:seed} only in the degrees with $\ell<-1$.
We prove in Lean that these ranks over $\mathbb C$ are equal to the values stated in this proof.
For $p=2$ in seven variables and for $p=2,3,4$ in eleven variables, we choose as many monomials of degree $p$ as the stated rank and verify that their images are linearly independent by evaluating linear functionals with integer coefficients on them.
The ranks in these degrees are therefore at least as large as stated, and they cannot be larger, since the dimensions in Eq.~\eqref{eq:rank} would then be negative.
In particular, multiplication by either cubic is injective on $E_2$.
It is then also injective on $E_0$ and $E_1$, which gives the remaining ranks.

For the matrix $M$ in Eq.~\eqref{eq:seedmatrix}, we prove that its rank modulo three is $6561$.
The cocycles $x_i$ in degree three and $y_j$ in degree five are given as linear combinations of ordered monomials with integer coefficients by the lists \texttt{left} and \texttt{right} in \nolinkurl{BPS/SeedData.lean}.
We verify in Lean that they are annihilated by $f_A$ and $f_B$, respectively, and compute the entries of $M$ modulo three up to an overall sign.
A candidate for the inverse of $M$ modulo three is computed by Gaussian elimination, and we verify in Lean that its product with $M$ is the identity matrix modulo three.
This verification does not assume that the elimination was carried out correctly.
The determinant of $M$ is therefore nonzero modulo three and hence nonzero as an integer, so $M$ is invertible over $\mathbb C$.

All of these computations are checked by the kernel of Lean, and the proof of Theorem~\ref{thm:main} uses only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The code is available at \url{https://github.com/masahiro-hoshino-921/susy-syk-bps}.
To check the proof, run \texttt{lake exe cache get}, \texttt{lake build}, and \texttt{lake env lean Verify.lean} in this order from the root directory of the repository.
The last command checks that the theorems proved in Lean agree with the statement of Theorem~\ref{thm:main} and prints the axioms on which they depend.

\section{Rank calculations for Theorem~\ref{thm:edges}}\label{app:finite}

We specify the cubics and mixed forms used for $n=21,25,29$ and describe how the coranks in Corollary~\ref{cor:grid} are computed.
All calculations are carried out over $\mathbb F_{251}$, and the coefficients below are integers reduced modulo $251$.
The conclusions hold over $\mathbb C$ as well, since a minor that is nonzero modulo $251$ is nonzero in characteristic zero.
If the cohomology outside $\ell=\pm1$ vanishes over $\mathbb F_{251}$, it therefore also vanishes over $\mathbb C$ by Eq.~\eqref{eq:rank}.
The dimensions at $\ell=\pm1$ are then fixed by Eq.~\eqref{eq:index} over both fields, so the ranks agree in every degree.
By elimination with the pivots found modulo $251$, we thus obtain rational bases of the cohomology whose denominators are prime to $251$.
Consequently, the matrices below, including the Schur complements, are defined over the rational numbers and reduce modulo $251$ to the matrices that we compute.

\subsection{Cubics and mixed forms}

To reduce the size of the matrices, we choose cubics and mixed forms that are homogeneous of weight zero with respect to a grading by $\mathbb Z/3$ or $\mathbb Z/9$.
Number the variables from one.
In seven variables assign to them the weights $0,1,1,1,2,2,2$ modulo three, and in eleven variables the weights $0,1,1,2,3,4,5,6,7,8,8$ modulo nine, in this order.
The weight of a monomial is the sum of the weights of its variables.
To each monomial assign the integer $\nu=\sum_i2^{i-1}$, where $i$ runs over its variables.
Each ordered monomial of degree three and weight zero has the coefficient \begin{equation} 1+\bigl[((\nu+\sigma)^2+\sigma(\nu\bmod313)^3)\bmod1008\bigr]. \label{eq:coefficient} \end{equation}
All other coefficients of the cubic vanish.
We use $\sigma=11$, except that $\sigma=13$ for the second system when both systems of the pair have eleven variables.
By computing the ranks modulo $251$, we verified that these systems are concentrated at $\ell=\pm1$.
At $\ell=-1$ the part of the cohomology with a given weight has dimension $9$ in seven variables and $27$ in eleven variables.

The determinants in Table~\ref{tab:checks} depend on the bases of the cohomology at $\ell=-1$, which we fix as follows.
Order the monomials of each weight by increasing $\nu$.
For the degree $p$ corresponding to $\ell=-1$, bring the matrix of $f:E_p\to E_{p+3}$ to reduced row echelon form, using the leftmost available pivot in each step.
Each column without a pivot gives one vector in the basis of the kernel, and we take these vectors in the order of the columns.
Append them one by one to the matrix of $f:E_{p-3}\to E_p$, and retain those that increase the rank.
For the resulting representatives $u_j$ use $(S_i)_{jk}=\topc{u_j e_i u_k}$ in the original order of the variables.

The mixed forms are also homogeneous of weight zero.
For each pair of systems reduce all weights modulo three if one system has seven variables and modulo nine otherwise, and keep only the products $e_i e'_j$ whose weights sum to zero.
In Eq.~\eqref{eq:pairmatrix} use the coefficients \begin{align} \omega_{ij}=1+\bigl[\bigl(&173(k+i+ij)^3\notag\\ &+89(2i+j^2-k)^4\bigr)\bmod1008\bigr] \label{eq:mixedcoefficients} \end{align} with $k=102,211,5,7,23$ for the five matrices $X,Y,Z,Y_3,Z_3$, respectively.
Write $K=K_X(Y,Z)$ for the matrix in Eq.~\eqref{eq:three}, and let $W$ be the matrix in Eq.~\eqref{eq:seven} for $(Y_1,Y_2)=(Z_1,Z_2)=(Y,Z)$.

\begin{table}[t]
  \caption{\label{tab:checks}Determinants modulo $251$ for Corollary~\ref{cor:grid}.
    Here $g$ is the weight of the columns.
    The full blocks of $X$ and $K$ have order $d$, and those of $W$ have order $9d$.}
  \begin{ruledtabular}
    \begin{tabular}{crrrrr}
      Variables & $d$  & $g$ & $\det X$ & $\det K^\circ$ & $\det W^\circ$ \\ \hline
      $(7,11)$  & 2187 & 0   & 179      & 23             & 49             \\
                & 2187 & 1   & 43       & 130            & 227            \\
      $(11,11)$ & 6561 & 0   & 30       & 31             & 81             \\
                & 6561 & 1   & 20       & 54             & 205            \\
                & 6561 & 2   & 250      & 121            & 195            \\
                & 6561 & 3   & 43       & 118            & 238            \\
                & 6561 & 4   & 215      & 27             & 129
    \end{tabular}
  \end{ruledtabular}
\end{table}

\subsection{Determinants}

The matrices $X$, $K$, and $W$ split into blocks that pair weight $g$ with weight $-g$.
In each block take the columns of weight $g$ and the rows of weight $-g$.
Order the pairs of original weights lexicographically, with the first basis index varying fastest within each pair.
The rows and columns of $W$ are labeled by two additional indices with values $1,2,3$, one for each triple in $C$, and these come first in lexicographic order.
Up to sign, the blocks for $g$ and $-g$ are transposes of each other, so it suffices to consider the values of $g$ in Table~\ref{tab:checks}.

The coranks of $X$, $K$, and $W$ follow from the determinants of these blocks.
At $g=0$ the blocks of $K$ and $W$ are alternating of odd order and hence singular.
We therefore write $K^\circ,W^\circ$ for the blocks obtained by deleting the last row and column if $g=0$, and for the full blocks otherwise.
Since all determinants in Table~\ref{tab:checks} are nonzero, $X$ is invertible and $K$ and $W$ have corank one modulo $251$.
Their coranks over $\mathbb C$ are therefore at most one, as required in the proof of Theorem~\ref{thm:edges}.

The determinants in Table~\ref{tab:checks} can be reproduced with the Python script \nolinkurl{bps_cohomology_certificate.py}, which uses NumPy and is available at \url{https://github.com/masahiro-hoshino-921/susy-syk-bps}.
Those of $W^\circ$ are computed by block elimination.
Label the nine blocks of rows and columns of $W$ by $ij$, where $i$ and $j$ are the indices of the two triples.
Since $(Y_1,Y_2)=(Z_1,Z_2)=(Y,Z)$, the matrix $K$ couples, up to sign, block $13$ to block $32$, block $23$ to block $31$, and the difference of blocks $12$ and $21$ to block $33$.
The script uses these entries as pivots.
At $g=0$, where $K$ has a one-dimensional kernel, it uses $K^\circ$ instead and retains the components along $\ker K$ in the five blocks $12,13,23,31,32$.
The component in block $33$ is absent because the last row and column of $W$ were deleted.
With two further pivots on blocks $11$ and $22$, the calculation is reduced to a determinant of order at most $d+5$.
These operations are implemented in \nolinkurl{nine_blocks}.

All arithmetic is exact.
The script stores integers as floating-point numbers in the binary64 format and reduces them modulo $251$ to residues between $-125$ and $125$, without a numerical tolerance.
With these residues the largest intermediate sum, even after scaling a pivot row, is bounded by $250(125+6566\cdot125^2)<2^{35}$, below the exact integer limit $2^{53}$.
In the reduction, division by $251$ followed by rounding is unambiguous, since the exact quotient is at least $1/502$ from a half-integer.


\begin{thebibliography}{99}

  \bibitem{SachdevYe}
  S.~Sachdev and J.~Ye, Gapless spin-fluid ground state in a random quantum Heisenberg magnet, \href{https://doi.org/10.1103/PhysRevLett.70.3339}{Phys.\ Rev.\ Lett.\ \textbf{70}, 3339 (1993)}.

  \bibitem{Kitaev}
  A.~Kitaev, A simple model of quantum holography, talks at KITP, April 7 and May 27, 2015, \url{http://online.kitp.ucsb.edu/online/entangled15/kitaev/}.

  \bibitem{Fu}
  W.~Fu, D.~Gaiotto, J.~Maldacena, and S.~Sachdev, Supersymmetric Sachdev-Ye-Kitaev models, \href{https://doi.org/10.1103/PhysRevD.95.026009}{Phys.\ Rev.\ D \textbf{95}, 026009 (2017)}.

  \bibitem{Witten}
  E.~Witten, Constraints on supersymmetry breaking, \href{https://doi.org/10.1016/0550-3213(82)90071-2}{Nucl.\ Phys.\ B \textbf{202}, 253 (1982)}.

  \bibitem{Vegh}
  J.~Chryssanthacopoulos and D.~Vegh, Fortuity and fragility in supersymmetric SYK, \href{https://arxiv.org/abs/2608.12160}{arXiv:2608.12160} (2026).

  \bibitem{Chang}
  C.-M.~Chang, Y.~Chen, B.~S.~Sia, and Z.~Yang, Fortuity in SYK models, \href{https://doi.org/10.1007/JHEP08(2025)003}{J.\ High Energy Phys.\ \textbf{08} (2025) 003}.

  \bibitem{Sannomiya}
  N.~Sannomiya, H.~Katsura, and Y.~Nakayama, Supersymmetry breaking and Nambu-Goldstone fermions with cubic dispersion, \href{https://doi.org/10.1103/PhysRevD.95.065001}{Phys.\ Rev.\ D \textbf{95}, 065001 (2017)}.

  \bibitem{Kanazawa}
  T.~Kanazawa and T.~Wettig, Complete random matrix classification of SYK models with $\mathcal N=0$, $1$ and $2$ supersymmetry, \href{https://doi.org/10.1007/JHEP09(2017)050}{J.\ High Energy Phys.\ \textbf{09} (2017) 050}.

  \bibitem{Berkooz}
  M.~Berkooz, N.~Brukner, V.~Narovlansky, and A.~Raz, The double scaled limit of super-symmetric SYK models, \href{https://doi.org/10.1007/JHEP12(2020)110}{J.\ High Energy Phys.\ \textbf{12} (2020) 110}.

  \bibitem{Froberg}
  R.~Fr\"oberg, S.~Lundqvist, A.~Oneto, and B.~Shapiro, Algebraic stories from one and from the other pockets, \href{https://doi.org/10.1007/s40598-018-0088-z}{Arnold Math.\ J.\ \textbf{4}, 137 (2018)}.

  \bibitem{Moreno}
  G.~Moreno-Soc\'ias and J.~Snellman, Some conjectures about the Hilbert series of generic ideals in the exterior algebra, \href{https://doi.org/10.4310/HHA.2002.v4.n2.a19}{Homology Homotopy Appl.\ \textbf{4}(2), 409 (2002)}.

  \bibitem{Lundqvist}
  S.~Lundqvist and L.~Nicklasson, On generic principal ideals in the exterior algebra, \href{https://doi.org/10.1016/j.jpaa.2018.09.011}{J.\ Pure Appl.\ Algebra \textbf{223}, 2615 (2019)}.

  \bibitem{Lean}
  L.~de Moura and S.~Ullrich, The Lean 4 theorem prover and programming language, in \href{https://doi.org/10.1007/978-3-030-79876-5_37}{\emph{Automated Deduction---CADE 28}, Lecture Notes in Computer Science \textbf{12699} (Springer, Cham, 2021), p.~625}.

  \bibitem{mathlib}
  The mathlib Community, The Lean mathematical library, in \href{https://doi.org/10.1145/3372885.3373824}{\emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs} (ACM, New York, 2020), p.~367}.

\end{thebibliography}
\end{document}